\documentclass[11pt]{article}
\usepackage[margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\Cl}{\operatorname{Cl}}

\title{Realizing Iwasawa modules in noncyclotomic towers: exponent $p^2$ and extensions}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For each odd prime \(p\), every finitely generated \(\Z_p[[T]]\)-module
annihilated by \(p^2\) is realized, up to isomorphism, as the unramified
Iwasawa module of a noncyclotomic \(\Z_p\)-extension of a number field.
In the constructed tower the ordinary ideal class groups at every finite
layer have \(p\)-parts equal to the corresponding coinvariants. The
construction controls local characters to finite precision while
preserving, at all layers, the divisibility required for nonsplit
extensions of modules.
The same construction also covers specified finite extensions and a further bounded-exponent class at odd primes. A separate explicit family at (p=2) is included.
\end{abstract}

Fix an odd prime \(p\). Put \(\Lambda=\Z_p[[T]]\), \(\gamma=1+T\),
\(R_e=\Lambda/p^e\) and \(\omega_n=\gamma^{p^n}-1\).
For a number field \(E\), write \(A(E)=\Cl(E)[p^\infty]\).
An unramified Iwasawa module means the norm inverse limit of these
ordinary ideal class groups' \(p\)-parts.
\begin{theorem}\label{main}
Let \(M\) be a finitely generated \(\Lambda\)-module with \(p^2M=0\).
There is a noncyclotomic \(\Z_p\)-extension \(K_\infty/K_0\) and a choice
of generator of its Galois group such that
\[
 \varprojlim_n A(K_n)\simeq M,\qquad A(K_n)\simeq M/\omega_nM
 \quad(n\geq0).
\]
Here \(K_n\) is the degree-\(p^n\) layer and the maps on the right are
the natural reductions. Exactly one prime ramifies in \(K_\infty/K_0\);
it is above \(p\) and is totally ramified.
\end{theorem}
Ozaki's Question A asks for realization of every finitely generated
torsion module, not merely modules in this theorem's exponent range
\cite{Ozaki}. Ozaki proves realization of every finite module and, for
odd \(p\), constructs examples with module \((\Lambda/p)^m\).
The assertion here concerns exact isomorphism, including nonsplit
modules, not determination up to pseudo-isomorphism. It does not
settle the case of general torsion modules.

\section{Presentations and stability}
Write \(\Omega=R_1\). Choose a decomposition of \(pM\) into its free
\(\Omega\)-part and a finite summand \(D_0\). Lift a basis of its free
part to elements \(x_i\) of \(M\) with the stated basis equal to \(px_i\).
The \(x_i\) generate a free \(R_2\)-module \(W_2\): multiply a purported
relation by \(p\) to see its coefficients lie in \(pR_2\), then use
independence of the \(px_i\). Lift a basis of a free summand of
\(M[p]/pM\) to \(M[p]\); the lifts generate a free \(\Omega\)-module
\(W_1\) disjoint from \(pM\). Thus \(W=W_2\oplus W_1\) has finite
quotient \(D=M/W\), since the kernel and image of
\(p:M/W\to pM/pW_2\) are finite.

Let \(e_1,\ldots,e_r\in\{1,2\}\) be the additive elementary exponents
of \(D\), and set \(V=\bigoplus_j R_{e_j}\).
Choose lifts \(y_j\) of the additive generators so that \(py_j\in D_0\),
subtracting elements of \(W_2\) as needed. This ensures \(p^{e_j}y_j=0\).
Write the action of \(T\) on \(D\) as a matrix \(A\) respecting these
exponents and put \(B=TI_r-A\). Then \(A\bmod p\) is nilpotent. Each
relation \(Ty_j-\sum_i A_{ij}y_i\) belongs to \(W\) and is annihilated
by \(p\), since its \(p\)-multiple is in \(D_0\cap W=0\).
Taking negatives of these relations gives a map \(Z:R_2^r\to W[p]\)
such that
\[
 M\simeq \coker\!\left(R_2^r\xrightarrow{(B,Z)} V\oplus W\right).
 \tag{1}
\]
Indeed, the quotient by \(W\) of this presentation is \(D\), by
evaluation at \(A\) in \(V\); the natural surjection onto \(M\) is
injective on the image of \(W\), hence injective. Evaluation is valid
since \(A\) is nilpotent on the finite group \(D\).

We will approximate \(B,Z\) by \(B',Z'\), keeping \(Z'\) in \(W[p]\)
exactly. Write \(\mathfrak m=(p,T)\). Because \(\coker B\) is finite,
\(\mathfrak m^c V\subseteq \im B\) for some \(c\). An error in
\(\mathfrak m^{c+L}V\) gives \(B'=B(I+U)\) with every entry of \(U\) in
\(\mathfrak m^L\). Reverse this column change. For \(L\) sufficiently
large the remaining error in the bottom block, viewed in the free
\(\Omega\)-module \(W[p]\), is divisible by \(T^r\).
Since \(\det (B\bmod p)=T^r\), the adjugate expresses it as a map
\(V/pV\to W[p]\) composed with reduction of \(B\); subtract it by a row
operation. If \(r=0\) there are no relations. Thus sufficiently deep
approximation, also after dividing the \(R_2\) rows of \(Z'\) by \(p\),
preserves (1). We use the precision ideal \((\omega_t)\) for a
sufficiently large fixed \(t\).

\section{An arithmetic base and its units}
Choose an imaginary quadratic \(k\) in which \(p\) is inert, with
\(A(k)=0\) and \(k\cap\Q(\mu_{p^\infty})=\Q\).
For \(p\equiv3\bmod4\) take \(k=\Q(i)\). Otherwise take the least
positive quadratic nonresidue \(u\bmod p\) and \(k=\Q(\sqrt{-u})\).
The least nonresidue is squarefree. In the latter case \(-u\) is a
nonresidue and Minkowski's bound bounds the class number by
\[
 \sum_{j\le x}\tau(j)\le x(1+\log x),\qquad x=4\sqrt p/\pi.
\]
This is less than \(p\) for \(p\ge17\); for \(p=5,13\) the indicated sums
are \(3,8\). The unique quadratic subfield in the cyclotomic \(p\)-tower
is different from the chosen field. Class field theory applied to the
minus rank-one direction in the local units gives the anticyclotomic
\(\Z_p\)-extension \(k_\infty/k\). Its sole \(p\)-prime is totally
ramified, since an unramified first layer would contradict \(A(k)=0\).
Write \(k_m\) for its layers, \(x\) for a topological generator, and \(c\)
for complex conjugation, so \(cxc=x^{-1}\). Every rational prime inert
in \(k\) away from \(p\) splits completely in \(k_\infty/k\), because a
reflection has square one.

We record the descent used repeatedly. If \(E'/E\) is a cyclic
\(p\)-extension totally ramified at just one finite prime and unramified
elsewhere, with no real ramification, then
\[
 A(E')_{\Gal(E'/E)}\xrightarrow{\,N\,} A(E)
 \tag{2}
\]
is an isomorphism. In the Galois group over \(E\) of the Hilbert
\(p\)-class field of \(E'\), the commutator is generated by the
commutators of one lift of a cyclic generator with the abelian kernel.
Consequently the largest abelian subfield over \(E\) corresponds to
the coinvariants. In this abelian quotient, inertia at the unique
ramified prime maps isomorphically onto \(\Gal(E'/E)\), since the upper
extension is unramified. Killing inertia therefore gives exactly the
Hilbert \(p\)-class field of \(E\), and reciprocity identifies the map
with the norm. This proves (2). It also proves \(A(k_m)=0\) for all \(m\)
by Nakayama over the local group ring of the cyclic \(p\)-group.

Choose a rational prime \(q_*\) inert in \(k\), congruent to \(1\bmod p\),
such that \(p\) is not a \(p\)-th power modulo \(q_*\). To do so use
Chebotarev in the splitting field of \(X^p-p\) over \(\Q(\mu_p)\),
together with \(k\); the Kummer part is nonzero since
\(\Q(p^{1/p})/\Q\) is not Galois and hence cannot lie in the cyclotomic
field. The quadratic and \(p\)-parts over \(\Q(\mu_p)\) are disjoint.
Let \(J/\Q\) be the cyclic degree-\(p\) subfield of conductor \(q_*\)
and put \(U_m=k_mJ\). Every \(A(U_m)\) vanishes: first \(U_0/k\)
satisfies (2) at the unique prime over \(q_*\); next \(p\) is inert
in \(J\) and \(U_m/U_0\) satisfies (2) at its sole \(p\)-prime.
The fields \(U_m\) are disjoint from \(\Q(\mu_{p^\infty})\): their
maximal abelian subfield over \(\Q\) is \(kJ\), and \(J\) ramifies at
\(q_*\).

Write \(P(E)=\mathcal O_E[1/p]^\times\otimes\Z_p\) and \(G_m=\Gal(k_m/k)\).
Over \(\Z_p[G_m]\), \(P(U_m)\) is free of rank \(p\), and \(P(k_m)\)
is free of rank one. For clarity, for each vertical interval the
first cohomology of the \(p\)-unit lattice vanishes by Hilbert 90
and the ideal sequence away from \(p\): invariant ideals descend
because the interval is unramified away from \(p\), and the lower
\(p\)-class group is trivial. Completion preserves the computation
by flatness over \(\Z\). The rational character of the \(p\)-unit
lattice by Dirichlet's theorem is a sum of regular characters:
the complex places form free orbits and the sole \(p\)-prime
cancels the trivial term. Its Herbrand quotient is one. Thus the
vertical norm induces an isomorphism of coinvariants with the
lower lattice. Lift generators by Nakayama and compare
\(\Z_p\)-ranks to obtain freeness.

Choose compatible norm bases \(u_{m,h}\) for \(0\le h<p\), fixed
by \(c\), with valuation one at the unique \(p\)-prime; take the
basis element \(u_{m,0}\) from \(P(k_m)\). At \(m=0\) complex
conjugation acts trivially on the \(p\)-unit lattice of the CM
field \(kJ\) (it acts trivially on its rational character, hence
on the torsion-free lattice). Use \(p\) and \(p\) plus each of
a basis of the ordinary units in additive notation. Subsequent
norm lifts can be averaged by \((1+c)/2\), retaining valuation one
since the vertical primes are totally ramified. The norm
\[
 N_{U_m/k_m}P(U_m)=pP(k_m)
 \tag{3}
\]
is an equality of lattices. To see this, collect the \(p\)-th power
residue symbols at the primes over \(q_*\) in \(k_m\). Modulo \(p\)
this is a homomorphism from the rank-one regular module
\(P(k_m)/p\) to the regular module on the primes. Its augmentation
on a basis element is the symbol of \(p\) at \(q_*\) in \(k\),
which is nonzero because the residue degree is two and \(p\) is odd.
The group ring is local, so the map is an isomorphism.
At those primes the norms from \(U_m\) are \(p\)-th powers on
residues, by total tame ramification; hence the norm image is
contained in \(pP(k_m)\), while norms of lower elements give the
reverse inclusion. Put \(\rho=p^{-1}N_{U_m/k_m}\). These projections
are integral and commute with all vertical maps and reflections.

\section{Prescribing finite local data}
Take \(d=p^N\) large, set \(F_n=U_{N+n}\), \(F=F_0\), and
\(\gamma=x^d\) above \(F\). The inverse limit \(P_\infty\) of the
\(P(F_n)\) is free over \(\Lambda\), with basis
\[
 v_{i,h}=x^i u_{\infty,h},\qquad |i|\le(d-1)/2,\quad 0\le h<p.
\]
It reduces modulo \(\omega_n\) to \(P(F_n)\). The valuation map
\(\epsilon\) is the sum of the augmentations of these coordinates.
The reflection \(c_i=x^{2i}c\) fixes \(v_{i,h}\), inverts \(\gamma\),
and sends \(x^j u_{\infty,h}\) to \(x^{2i-j}u_{\infty,h}\).

Let \(q\) be inert in \(k\), congruent to \(1\bmod p^2\), and
distinct from all previously used primes. Choose a compatible
prime above it in the vertical tower, and a residue character
of order \(p^e\), \(e=1\) or \(2\). At layer \(n\), collecting
its evaluations at all vertical translates gives
\[
 L_{w,n}(z)=\sum_{g\in \Gal(F_n/F)}\chi_w(g^{-1}z\bmod w_n)\,g.
 \tag{4}
\]
These maps are linear over the finite group rings and compatible
with vertical norms. We use two choices:
\begin{enumerate}
\item If \(q\) splits in \(J\), at fixed finite precision \(t\) an
arbitrary \(c_i\)-equivariant row \(P(F_t)\to R_e/(\omega_t)\) is
available, with a prime fixed by \(c_i\).
\item If \(q\) is inert in \(J\), similarly prescribe an equivariant
row \(\psi\) on the lower \(k\)-tower and pull its residue character
back by the residue norm. The resulting row on \(P_\infty\) is
exactly \(p\psi\rho\) at \emph{all} levels by (3).
\end{enumerate}
In either choice, one can simultaneously prescribe the character
on \(p\)-adic principal generators of earlier distinct primes of
\(F\), provided their \(c_i\)-translates are different; in the second
choice use the norm of each generator to the lower \(k\)-tower and
require its prime to split in \(J\).

Here are the details of this local selection. Let \(E=F_t\) in the
first choice and \(E=k_{N+t}\) in the second. The identity coefficient
of the desired row is a \(c_i\)-invariant functional on \(P(E)\).
For the added generators, work in the \(p\)-completion of the
\(S\)-unit group, allowing all conjugates of their supports.
Each earlier prime admits a \(p\)-adic principal generator because
\(A(F)=0\): divide a principalization by the prime-to-\(p\) exponent.
The extra valuation coordinates in the \(S\)-unit group are
independent, since \(A(E)=0\), and they split off as \(\Z_p\)-modules.
A generator in a lower field contributes valuation one at its lifts,
and in the second choice its norm also has valuation one below since
the earlier prime splits in \(J\). Independent supports for different
rational primes, and distinct reflected supports, let one extend the
functional while assigning all specified values. Average to ensure
\(c_i\)-invariance.

Over \(E'=E(\mu_{p^2})\) these values give an element \(v\) of the
Kummer group of the \(p^e\)-th roots of the selected \(S\)-units.
Indeed \(E^\times/E^{\times p^e}\to
E'^\times/E'^{\times p^e}\) is injective: the cohomological kernel
\(H^1(\Gal(E'/E),\mu_{p^e})\) vanishes by the central order-\((p-1)\)
cyclotomic action; the \(S\)-units are saturated. Lift the specified
reflection on \(E\), with trivial cyclotomic component on \(E'\), to
an element \(s\) of order two in the Kummer extension. Such a lift
exists because the kernel has odd order. Since \(v\) is fixed by
the reflection, \((v/2)s\), in additive kernel notation, squares to
\(v\). In the second choice add a generator in \(\Gal(J/\Q)\);
the required disjointness over \(E'\) follows because the
order-\((p-1)\) cyclotomic action is scalar on the Kummer group
and trivial on \(E'J/E'\), with \(J\cap E'=\Q\) by ramification at
\(q_*\). Chebotarev gives infinitely many such rational primes with
a chosen prime realizing the specified Frobenius. Squaring
Frobenius gives the residue symbol over \(\F_{q^2}\) by Kummer
reciprocity. For the second choice use the norm from the upper
residue field to \(\F_{q^2}\); it is surjective, so the pulled-back
character retains order \(p^e\). Formula (4) recovers the whole row
from its identity coefficient.

\section{Constructing the tower}
Use \(P=P_\infty/p^2\). Let \(C^0:P\to R_2^{m_0}\) sum each pair
\(v_{j,0},v_{-j,0}\), \(1\le j\le r\), and retain every other
coordinate separately. Its kernel has basis \(k_j=v_{j,0}-v_{-j,0}\).
Each row is equivariant under the reflection about its singleton
index or about zero for a pair. Choose an index \(l>2r+1\) with
\(l,2l\pm j\) in the representative range; choose one distinct singleton index \(s_\nu\) for each cyclic
summand of \(V\oplus W\) of the zeroth basis, outside these
indices and the paired indices. Increase \(N\) as necessary before fixing \(t\).

Extend the desired \(B,Z\) on the \(k_j\)'s to rows \(B^0,Z^0\)
on \(P\) equivariant for \(c_l\). Put the desired value on
\(v_{j,0}\), put zero on \(v_{-j,0}\), prescribe their reflected
values with \(\gamma\) inverted, and use zero elsewhere.
For every \(R_2\) row of \(Z^0\), first divide the desired values
by \(p\) and make the same extension on the lower \(k\)-tower
modulo \(p\), then lift equivariantly to \(R_2\) (by averaging)
and use \(p\psi\rho\). The projection is the identity on the
zeroth basis, so this still gives the desired values on the
\(k_j\)'s. All lower rows are zero on \(v_{l,0},v_{s_\nu,0}\).
In all other coordinates an \(R_2\) row of \(Z^0\) may have
values linked by \(\rho\), and no independent zero is claimed.

For lower rows of exponent \(e\), let \(\sigma\) sum their
coordinates with weights \(p^{2-e}\) in \(R_2\). Replace the
\(l,0\) row of \(C^0\) by \(C^0_{l,0}-\sigma(B^0,Z^0)\), which is
still \(c_l\)-equivariant. Use the first local choice for all the
baseline rows from this modified matrix. Their primes therefore
split in \(J\). Use the first local choice for the \(B^0\) rows
and the exponent-one \(Z^0\) rows, and the second for the
exponent-two \(Z^0\) rows. Use distinct rational primes for all
rows. The last choice is made modulo \(p\) after division by \(p\),
so that every exponent-two bottom row is exactly divisible by
\(p\), not just modulo \(\omega_t\). Add \(\sigma\) of the actual
lower rows back to the actual \(l,0\) baseline row to define
the resulting matrix \((C,B_*,Z_*)\). It agrees with
\((C^0,B^0,Z^0)\) modulo \(\omega_t\), also after dividing the
appropriate bottom rows by \(p\).

At the base, the weighted sum of the raw residue characters
equals valuation on \(P(F)/p^2\): this is obtained by augmentation
from the congruence, as \(\omega_t\) has zero augmentation.
It vanishes on ordinary units and is surjective on the local
units at each baseline prime. By the ray class exact sequence
and \(A(F)=0\), this sum defines a cyclic extension \(L/F\) of
degree \(p^2\) with exactly the specified ramification and inertia
orders. At \(p\) it is unramified and inert: the Artin value
of a uniformizer is, up to sign, the weighted sum of its
\(p\)-adic principal generator, which has valuation one.
Consequently \(K_n=LF_n\) forms a vertical tower with exactly one
ramified prime, totally ramified, and the horizontal ramification
orders do not change. The tower is noncyclotomic. The original
cyclotomic and anticyclotomic \(\Z_p\)-extensions over \(k\)
are disjoint, since complex conjugation acts respectively as
identity and inversion and \(p\) is odd. They cannot become the same
infinite extension after a finite base change.

\section{Ordinary class groups and the limit}
Put \(\Delta=\Gal(L/F)\). At layer \(n\), let \(Y_n\) be the direct
sum of the local inertia quotients
\((\Z/p^e)[\Gal(F_n/F)]\), with one row for each chosen prime.
Let \(\eta_n:Y_n\to \Z/p^2\) be the weighted augmentation sum
in the \emph{raw} coordinates and \(D_n^{\mathrm{loc}}\) the
map of local residues on ordinary units. Class field theory gives
\[
 A(K_n)_\Delta=\ker\eta_n\big/\im D_n^{\mathrm{loc}}.
 \tag{5}
\]
In detail, the maximal abelian extension over \(F_n\) containing
\(K_n\) and unramified over it is obtained by imposing the local
inertia kernels of \(K_n/F_n\) and allowing no other ramification.
Its group is \(Y_n/\im D_n^{\mathrm{loc}}\), as
\(A(F_n)=0\). Agreement of the inertia quotients is equivalent
to being unramified over \(K_n\). Restricting to \(K_n\) is the
map \(\eta_n\); the cyclic commutator argument from (2) identifies
its kernel with the coinvariants. Reciprocity gives transition maps
by addition on the local rows, since the chosen primes split in
the vertical tower. This is the ordinary, not the \(p\)-inverted,
class group; the unramified prime above \(p\) is not required to
split in its Hilbert class field.

We now justify a choice deferred in the lower residue characters.
Let \(\mathfrak p_\nu\) be the baseline prime corresponding to
\(s_\nu\). In \(L\) its unique prime has a Frobenius in (5) represented
by its local uniformizer; total ramification gives residue degree
one. Removing a \(p\)-adic principal generator \(\alpha_\nu\) of
\(\mathfrak p_\nu\), the other coordinates equal
\(-\chi_w(\alpha_\nu)\). Its own raw coordinate is uniquely
determined by \(\eta_0=0\) because it is a baseline coordinate
of weight one. All baseline contributions outside this coordinate
are fixed before the lower primes are chosen. The triangular row
operation can change the adjustment coordinate \(l,0\) only.
To eliminate the baseline coordinates, use a section \(\iota\)
of \(C^0\bmod T\) given by singleton coordinates and one coordinate
per pair. For a baseline vector of zero total sum its lift
\(\iota\) is an ordinary unit modulo \(p^2\).
Since \((B^0,Z^0)\iota\) vanishes on coordinates \(s_\nu,l,0\),
the variable contributions in those two baseline positions
cannot change the adjusted lower coordinates. Thus the lower
coordinates after elimination are exactly
\(-\chi_w(\alpha_\nu)\) plus already fixed constants. Their
values can be prescribed independently by the local selection:
\(c_l\) sends each earlier baseline support to a different support,
since \(s_\nu\ne l\bmod d\), even before passing to \(J\).
Choose the adjusted representatives to be the standard generators
of \(V/TV\oplus W/TW\). They generate its quotient (5).

Nakayama for the finite cyclic \(p\)-group \(\Delta\) now gives
generation of \(A(K_0)\) by these same prime classes. Each such
prime splits in the vertical tower: its prime below in \(F\)
splits there, and taking the compositum with \(L\) preserves
splitting at these primes of \(L\). By (2) the norms from each
\(A(K_n)\) induce the corresponding vertical coinvariants
\(A(K_0)\), so another application of Nakayama gives generation
by all primes above the selected primes. Each is fixed by
\(\Delta\) because the horizontal ramification is total there.
Thus \(A(K_n)_\Delta=A(K_n)\) at every layer.

Take inverse limits in (5). Finite groups satisfy the
Mittag--Leffler condition, and compatible images are the images
of compatible elements by compactness. The unit domains can all
be reduced modulo \(p^2\), where ordinary units are exactly the
kernel of valuation; there are compatible valuation-one elements.
The raw weighted sum becomes the baseline augmentation in
the \((C,B_*,Z_*)\) coordinates. Thus
\[
 X=\ker\!\left(R_2^{m_0}\oplus V\oplus W
       \xrightarrow{\epsilon_C}\Z/p^2\right)
        \big/(C,B_*,Z_*)(\ker\epsilon).
 \tag{6}
\]
Choose the \(\Lambda\)-linear section \(\iota\) of \(C^0\) using
the same singleton and paired coordinates as above. Since
\(C\iota\equiv I\bmod\omega_t\), it is invertible. Baseline vectors
of zero augmentation sum are eliminated via
\(\iota(C\iota)^{-1}\); their lifts are in \(\ker\epsilon\)
because \(\epsilon_C C=\epsilon\). The remaining relations are
the images of the basis
\(k_j-\iota(C\iota)^{-1}Ck_j\) of \(\ker C\).
This basis agrees with \(k_j\) modulo \(\omega_t\). Applying
\(B_*,Z_*\) gives the desired precision relative to \(B,Z\),
including precision after division by \(p\) on rows of exponent
two. Stability of (1) gives \(X\simeq M\).
Finally (2) between every pair of vertical layers gives
\(A(K_n)\simeq X/\omega_nX\). Indeed compatible elements whose norms
to layer \(n\) vanish are in \(\omega_n X\):
each higher layer admits a preimage under \(\omega_n\) by (2),
so compactness gives compatible preimages of every finite
truncation. This also establishes compatibility of the maps as
claimed.

\section{Higher exponent realization}
The preceding construction also realizes the following classes of
modules, with the same ordinary class group formula at every finite
layer. In both statements \(p\) is odd and the modules are finitely
generated over \(\Lambda\).
\begin{theorem}\label{higher}
Let \(M\) be annihilated by a power of \(p\).
\begin{enumerate}
\item If \(pM\) is a direct sum of a finite module and finitely many
modules \(\Lambda/(p^{g_i})\), with \(g_i\geq1\), then \(M\) is
realizable.
\item If \(M\) is an extension of a finite direct sum of modules
\(\Lambda/(p^{b_i})\), with \(b_i\geq1\), by a finite module, then \(M\)
is realizable for every extension class.
\end{enumerate}
The extensions of number fields may again be taken noncyclotomic
and totally ramified at their unique ramified prime above \(p\).
\end{theorem}

\subsection{A local prescription with exact divisibility}
Fix \(a\geq2\), replace the auxiliary field \(J\) by one of degree
\(H=p^a\), and take \(q_*\equiv1\bmod p^a\) with the same
non-\(p\)-th-power condition. The Chebotarev argument is unchanged,
since no abelian extension of \(\Q\) contains \(p^{1/p}\).
The proof of (3), now using power residue symbols modulo \(p^a\),
gives \(N_{U_m/k_m}P(U_m)=p^aP(k_m)\): the rank-one group-ring
map remains invertible by its nonzero augmentation modulo \(p\).
With \(g\) a generator of \(\Gal(J/\Q)\), put
\[
 {\mathcal B}=\Z_p[\langle g\rangle]/(1+g+\cdots+g^{H-1}),\qquad
 W'_m=\ker N_{U_m/k_m}.
\]
Thus \(P(U_m)=P(k_m)\oplus W'_m\) integrally. Moreover \(W'_m\)
is free of rank one over \({\cal B}[G_m]\). In fact,
\(W'_m/(g-1)W'_m=H^1(\langle g\rangle,P(U_m))\).
Hilbert 90 and the exact sequence of ideals away from \(p\) identify
this group with the invariant ideals modulo extensions of ideals,
on their \(p\)-primary parts: both fields have trivial \(p\)-class
groups. Only the primes over \(q_*\) contribute, each contributing
\(\Z/p^a\), and they are freely permuted by \(G_m\).
Nakayama and equality of the \(\Z_p\)-ranks now give freeness.
The vertical norms commute with the splitting projection and are
surjective. Hence one can choose norm-compatible generators \(w_m\),
fixed by \(c\) by averaging, just as for the earlier unit bases.
Use the basis of \(P(U_m)\) consisting of \(u_{m,0}\) and
\(u_{m,0}+g^j w_m\) for \(0\leq j\leq H-2\), with their \(G_m\)-translates.

Here is the strengthened local prescription. Given an exponent
\(e\leq a\) and a divisibility threshold \(0<b<e\), one can choose a
residue character of order \(p^e\) such that its row on \(P_\infty\)
lands in \(p^b R_e\) at every layer, is zero on the lower \(k\)-unit
component, and on the finite layer \(t\) attains any prescribed
reflection-equivariant row after division by \(p^b\) on the orbit of
the first basis element \(u_{N+t,0}+w_{N+t}\). Other orbits in the
\(J\)-direction can be linked by the construction; no independent
prescription on them is asserted. One can still independently
prescribe the character modulo \(p^e\) on the earlier split-prime
principal generators.

To prove the prescription put \(\delta=1+p^b\bmod p^a\).
Use a rational Frobenius whose finite restrictions are the
chosen reflection \(c_i\), the generator \(g\), and \(\delta\) in
the cyclotomic factor. The fields are disjoint as in the preceding
section. The element has order \(2H\). Over
\(E'=F_t(\mu_{p^a})\) include the \(p^e\)-th roots of the relevant
\(S\)-units of \(F_t\), and write their Kummer group additively as
\(B_0\). A lift of an order-\((p-1)\) cyclotomic generator acts by a
scalar with scalar minus one invertible on \(B_0\). This element is
central in the downstairs group. Its centralizer upstairs maps
isomorphically onto that group: for any lift, there is exactly one
correction by \(B_0\) making it commute. We may thus take an
order-\(2H\) lift \(s\) of the specified Frobenius. For \(v\in B_0\),
the \(2H\)-th power of \(vs\), acting on the \(S\)-units as a
functional, corresponds to
\[
 (1+c_i)\sum_{j=0}^{H-1}\delta^j g^j v;
 \quad g^j v \text{ denotes }z\longmapsto v(g^{-j}z).
 \tag{7}
\]
This follows by summing the \(2H\) iterates: \(2\) and \(H\)
are coprime, the cyclotomic weight has order dividing \(H\),
and the order-two part acts trivially on roots of unity.
The residue field upstairs is \(\F_{q^{2H}}\), which admits a
character of order \(p^e\), since \(\delta^H=1\bmod p^a\).
The character reduced modulo \(p^b\) factors through the norm
to \(\F_{q^2}\), since that field contains the \(p^b\)-th roots
of unity. Also the inclusion of the lower residue group into the
upper residue group multiplies cyclic coordinates by
\((q^{2H}-1)/(q^2-1)\), whose \(p\)-valuation is \(a\) by the
odd-prime valuation formula. Thus the full character vanishes on
the lower units at every layer. The norm identity above makes the entire
row divisible by \(p^b\), including outside the layer where the
prescription is made.

On lower units, (7) vanishes modulo \(p^e\), as
\(\sum_{j<H}\delta^j\equiv0\bmod p^a\) by the odd-prime
valuation formula for \((1+p^b)^H-1\). On \(W'_{N+t}\) the
norm operator \(1+\cdots+g^{H-1}\) is zero. Dividing the
remaining operator on its argument by \(p^b\) gives
\[
 \Theta_\delta=\sum_{j=0}^{H-1}
       \frac{(1+p^b)^j-1}{p^b}g^{-j}.
\]
Modulo \(p\) this is \(\sum_{j<H}jg^{-j}\), equal to a unit
times \((g-1)^{H-2}\) in
\(\F_p[g-1]/((g-1)^{H-1})\), by differentiating the geometric sum.
In particular the \(G_{N+t}\)-translates of
\(\Theta_\delta w_{N+t}\) are linearly independent modulo \(p\),
so they span a primitive \(\Z_p\)-submodule. Evaluation on it
may be prescribed freely modulo \(p^{e-b}\), and the
reflection average in (7) provides exactly the invariant
functionals. The separate prime-generator evaluations stay
free modulo \(p^e\) because the prime split in \(J\): its
\(g\)-orbit has independent valuation supports, and its
reflected support is different. Prescribing only one
coordinate in such a support orbit gives an arbitrary value
in (7). Chebotarev finishes the construction. For threshold
\(b=0\) use the split case of ordinary local prescription;
for \(b=e\) use the inert case with trivial cyclotomic factor,
whose row on units vanishes exactly by the norm identity.

For these strengthened rows the matrix construction changes only as
follows. Place the paired source columns on the first \(J\)-basis
orbit, reserving the adjustment coordinate and all distinguished
baseline singleton indices on the zeroth orbit. Prescribe the
desired column at \(+j\), zero at \(-j\), and impose equivariance
on its reflection. The linked remaining \(J\)-coordinates are
first determined in the finite quotient, then lifted equivariantly;
the zeroth-orbit zeros remain zero. Accordingly the adjustment
row is known before choosing any prime. At specified positive
divisibility divide by the corresponding power of \(p\) before
lifting. The weighted sum for the adjustment row uses \(p^{a-e}\)
on rows of target exponent \(e\); all baseline rows now have
exponent \(a\). The proof of (5) is unchanged, as is the proof
that chosen totally ramified prime classes generate and give
ordinary class groups. The inverse-limit elimination yields
the prescribed matrix on the chosen paired columns modulo
\(\omega_t\), and it gives that same precision after dividing
each prescribed divisible row by its designated power of \(p\).

\subsection{The two algebraic applications}
For the first assertion of Theorem~\ref{higher}, write
\(pM=D_0\oplus\bigoplus_i R_{g_i}\), with \(D_0\) finite.
Lift cyclic generators of its infinite factors to \(x_i\in M\)
whose multiples \(px_i\) are those generators. Their submodule
\(W_+\) is isomorphic to \(\bigoplus_i R_{g_i+1}\).
Indeed multiplying a relation by \(p\) forces the coefficient
of each \(x_i\) to be divisible by \(p^{g_i}\), and applying
independence to the resulting coefficients of the \(px_i\)
forces one further \(p\). Also \(W_+\cap pM=pW_+\):
if \(w\in W_+\cap pM\), the coefficients of \(pw\) belong to
\(p\) times the corresponding summands of \(pM\).
Choose a free basis of the free part of \(M[p]/(pM)[p]\) over
\(\Omega\), and lift it to generate \(W_1\subset M[p]\).
The direct sum \(W=W_+\oplus W_1\) satisfies \(W\cap pM=pW_+\).
To see the last assertion, if \(w_++w_1\in pM\), multiplying
by \(p\) forces the coefficients of \(w_+\) to be \(p\)-divisible,
then \(w_1\in (pM)[p]\), hence \(w_1=0\).
The quotient \(D=M/W\) is finite: the map to \(pM/pW_+\)
induced by \(p\) has finite image, and its kernel is
\(M[p]/W[p]\), also finite.

Lift additive generators of \(D\) to \(y_j\in M\) with
\(py_j\in D_0\). If the generator has order \(p^{e_j}\), then
\(p^{e_j}y_j\) belongs to \(D_0\cap W=0\). As before the presentation
has top block \(TI-A\) and lower block in \(W[p]\).
On an \(R_f\) factor of \(W\), use the threshold \(f-1\)
of (7). The presentation stability proof still applies:
after division the lower target is over \(\Omega\), and the
same adjugate of \(B\bmod p\) absorbs the small error. This proves
assertion 1.

For assertion 2, choose lifts in \(M\) of the standard generators
of the quotient factors \(R_{b_i}\) and add generators of the
finite kernel, denoted \(D\). Take a surjection
\(Y=\bigoplus_h R_{e_h}\to M\) with exponents given by their
additive orders. Put \(b_h=b_i\) on quotient lifts and \(b_h=0\)
on kernel generators. Set \(Y'=\bigoplus_h p^{b_h}R_{e_h}\).
The map onto the original quotient has kernel exactly \(Y'\),
so \(Y'\) maps onto \(D\) and the kernel \(I\) of \(Y\to M\)
has finite index in \(Y'\). Choose a matrix \(Q:R_a^r\to Y'\)
with image \(I\). Use the strengthened local prescription with
threshold \(b_h\) and the same paired-column construction.
The resulting matrix \(Q'\) still lands in \(Y'\) and differs
from \(Q\) only by a map whose image lies in \(\omega_tY'\).
Since \(Y'/I\) is finite, for sufficiently large \(t\) one has
\(\omega_tY'\subseteq \mathfrak m I\). Lift the error column by
column on the right to get \(Q'=Q(I_r+U)\) with
\(U\in\mathfrak m M_r(R_a)\). Thus \(\im Q'=\im Q\), giving
the required exact realization independently of the extension
class of \(M\).

\section{A separate explicit family at \texorpdfstring{\(p=2\)}{p=2}}
The following family does not assert general realization at \(p=2\).
\begin{theorem}\label{dyadic-family}
Let \(s\geq1\) and choose distinct primes \(q_1,\ldots,q_s\equiv3
\bmod8\). Let \(k_n\) be the \(n\)-th layer of the anticyclotomic
\(\Z_2\)-extension of \(k=\Q(i)\), and put
\[
 K_n=k_n\!\left(\sqrt{(1+i)\prod_{j=1}^s q_j}\right).
\]
Then \(K_\infty/K_0\) is a noncyclotomic \(\Z_2\)-extension and
\[
 X\simeq \F_2[[T]]^{s-1}\oplus\F_2,\qquad
 A(K_n)\simeq(\Z/2)^{(s-1)2^n+1}\quad(n\geq0),
\]
with trivial \(T\)-action on the last summand.
\end{theorem}
The anticyclotomic tower is unramified away from \(2\); its sole
dyadic prime is totally ramified, since \(A(k)=0\).
Consequently (2) also gives \(A(k_n)=0\).
The first layer is \(k_1=k(\sqrt i)=\Q(\mu_8)\), as in
Hubbard--Washington, Section 4.2.\footnote{D. Hubbard and
L. C. Washington, \emph{Iwasawa invariants of some non-cyclotomic
\(\Z_p\)-extensions}, arXiv:1703.06550v1,
\url{https://arxiv.org/pdf/1703.06550v1}. Their Proposition 6
proves the unit-radical assertion used below; their Theorem 2
gives a lower bound on the \(\mu\)-invariant in their setting.}
The first quadratic layer, the quadratic field \(K_0/k\), and
the third quadratic subfield of their compositum are all ramified
at \(2\). For the latter two this follows from odd valuation of
their radicands at the prime \(1+i\). Thus all \(K_n/k\) are
totally ramified at \(2\), since a nontrivial unramified quotient
of their abelian \(2\)-groups would have a quadratic quotient.
The vertical tower satisfies (2).

Adjoining all \(\sqrt{-q_j}\) to \(K_0\) gives an unramified
extension of degree \(2^s\): the square classes are independent
by valuations, and their span cannot contain the defining
radicand of \(K_0\), which has odd dyadic valuation. Each
\(\Q(\sqrt{-q_j})\) is unramified at \(2\), and at \(q_j\) forming
the compositum introduces no greater tame \(2\)-inertia than
the existing quadratic inertia. At every other finite prime
these radicands introduce no ramification. For the unique prime
above \(q_j\) in \(K_0\), the Frobenius is trivial on all
other radicals, since every rational unit is a square in
\(\F_{q_j^2}\); for its own radical use \(\sqrt{-q_j}\) divided by
the defining radical of \(K_0\). The square class left in the
residue field is that of \(1+i\), up to inversion, which is
not a square since its norm is \(2\), a nonsquare modulo \(q_j\).
The Frobenius classes therefore generate the genus quotient of
order \(2^s\), which is the whole horizontal coinvariant group:
Chevalley's ambiguous class formula bounds its order by \(2^s\),
as there are exactly \(s+1\) ramified primes.
By Nakayama these primes generate \(A(K_0)\).
Their vertical translates generate all \(A(K_n)\), by (2)
and Nakayama just as above. All generators have order at most
two, because their squares come from \(k_n\), whose class number
is odd. They are all fixed by the horizontal involution.

Write \(N=2^n\). Hubbard--Washington, Proposition 6, gives
a nonsquare unit \(u_n\) of \(k_n\) whose square root generates
\(k_{n+1}\). At every prime over \(q_j\) the unit is locally
a square, because \(q_j\) splits throughout the anticyclotomic
tower. At every other odd prime the horizontal extension is
unramified and units are norms. Reciprocity gives the local norm
condition also at the unique dyadic prime; the Hasse norm theorem
then makes \(u_n\) a global norm from \(K_n\). The square-class
dimension of the units is \(N\). Thus Chevalley's formula,
using \(sN+1\) ramified primes and the nontrivial norm class of
\(u_n\) modulo unit squares, yields
\(\dim_{\F_2} A(K_n)\ge (s-1)N+1\).
At \(n=0\) equality is already known. At \(n=1\) the unit
\(\zeta_8\) is a nonsquare at primes above \(q_j\), since
\(v_2(q_j^2-1)=3\), and hence it is not a local norm from this
totally ramified quadratic extension. The norm index at this
layer is therefore exactly two, and the dimension is \(2s-1\).

By (2), \(X\) is a finitely generated \(\F_2[[T]]\)-module with
\(A(K_n)=X/T^{2^n}X\). If its free rank is \(r\) and its finite
cyclic exponents are \(d_\nu\), the dimensions are
\(rN+\sum_\nu\min(d_\nu,N)\).
The lower bound forces \(r\ge s-1\); the dimensions at \(n=0,1\)
show \(2s-(2s-1)=1\) cyclic exponent equals one. Hence
\(r=s-1\) and there are no other finite factors. Finally the
vertical extension is the base change of the anticyclotomic
one, which stays distinct from the cyclotomic one after finite
base change: their intersection over \(k\) can only have
exponent two since conjugation acts in opposite ways. This
completes the proof of Theorem~\ref{dyadic-family}.

\noindent AI tools used: ChatGPT
\end{document}